\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,mathtools}
\usepackage[margin=1.08in]{geometry}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\newcommand{\PaperFullLeanAssuranceStatus}[1]{%
  \PaperAssuranceStatus{\textbf{All proved results in this paper are formalized and verified in Lean.} #1}}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\dd}{\downarrow}

\newcommand{\eqr}{\equiv_r}
\PaperTitle{A fixed-defect reduction for ideal flags of posets}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{23 December 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
For posets of height $h$ and cardinality $h+m$, we prove that injectivity of ideal-flag counts through $r$ ranks at every height is equivalent to injectivity at the single height $2m^2-3m+1+(4m-3)\max(2,r-1)$, also with a fixed Greene-shape tail. The proof shortens two homogeneous bands with overlapping rank intervals or deletes a common unique extremum while preserving the counts, shape tails and nonisomorphism. For the tail $(2,2,1^4)$ the uniform four-rank question reduces to height $192$. A two-parameter family shows that three ranks do not suffice at any height at least four for this tail. Local identities for principal-ideal attachments provide further reconstruction tests.
\end{abstract}
\PaperFullLeanAssuranceStatus{The six numbered results have established status by machine-checked proof, and the auxiliary mathematical calculations are also checked. The project sources were rebuilt and checked again in a separate Lean kernel process, using prepared objects for pinned third-party dependencies and trusting Lean's kernel (Section~5). No qualified human mathematical examination is documented. The uniform four-rank sufficiency question at height $192$ remains open.}
\section{Introduction}
Let $P$ be a finite poset with $n$ elements. For $S=\{s_1<\cdots<s_d\}\subseteq\{1,\ldots,n-1\}$ let $f_S(P)$ count flags of order ideals $I_1\subset\cdots\subset I_d$ with $|I_j|=s_j$. Put $f_\varnothing(P)=1$. For $r\ge1$ write $P\eqr Q$ when $P,Q$ have the same size and $f_S(P)=f_S(Q)$ for every $|S|\le r$. These are the bounded-depth monomial coefficients of the naturally labeled $P$-partition generating series \cite{MW,Stanley}. The question is when they determine the order up to isomorphism.

Write $g_i(P)$ for the largest cardinality of a union of at most $i$ chains, with $g_0=0$. The Greene shape is the partition with successive parts $g_i-g_{i-1}$ \cite{Greene}. Height counts vertices, and the defect $m=n-h$ measures the number of elements outside a longest chain. Liu and Weselcouch showed that the full generating series determines the Greene shape \cite[Corollary 3.12]{LW}.

Longest-chain attachment descriptions also occur in work of Browning, Hopkins and Kelley on order-polynomial coincidences \cite[Lemmas 5.6--5.7]{BHK}. Their order polynomial aggregates weak-map counts over fiber sizes; here the individual bounded-depth coefficients are retained. Our earlier height reduction \cite{BarritzShort} used the entire series and a specific Greene tail. Here we keep an arbitrary defect and number of marked ranks. A rank interval associated with a homogeneous chain allows shortening even when the bands occupy different chain positions. The key step separates the partial-fraction terms by their degrees after scaling the colors. Bounding the union of the exceptional rank intervals then gives the height bound.

\pagebreak[3]
\begin{theorem}\label{thm:reduction}
Let $m,r\ge1$ and set
\[
 M=\max(2,r-1),\qquad \widehat h=2m^2-3m+1+(4m-3)M.
\]
Fix any partition $\tau$ of $m$. The following are equivalent: (i) for every height $h\ge\tau_1$, the flags at depth at most $r$ distinguish the isomorphism classes of Greene shape $(h,\tau)$; (ii) those flags distinguish the isomorphism classes of Greene shape $(\widehat h,\tau)$.

The same equivalence holds when (i) ranges over every height and each comparison is between posets of defect $m$ and common height, allowing their Greene tails to differ.
\end{theorem}

For $m=0$ each poset is a chain. For the tail $(2,2,1^4)$, the preceding ideal-flag study \cite{BarritzFlag} reports a provisional sharp depth-four bound through height seven. Theorem~\ref{thm:reduction} reduces the uniform four-rank question to height $192$ (cardinality $200$), with no claim that this finite test is yet practical or has been completed. Section 3 gives a full all-parameter difference formula for a family requiring four ranks. Section 4 gives identities for using a common intrinsic initial order to compare attachments.

\section{Shortening homogeneous bands}
Call a nonempty chain $B$ in an order $X$ a homogeneous band if every vertex outside it is below all, above all, or incomparable with all of $B$. Let $\ell_X=|B|$, $t_X$ be the number of vertices strictly below $B$, and $p_X$ the number incomparable with it. Associate to the band the rank interval
\[
 [L_X,U_X]=[t_X+p_X,t_X+\ell_X].
\]
An interval whose left endpoint exceeds its right endpoint is empty.

\begin{proposition}\label{prop:local}
Suppose $P\eqr Q$ and choose homogeneous bands, possibly of different lengths and located anywhere in their respective orders, such that
\[
 \min(U_P,U_Q)-\max(L_P,L_Q)\ge M=\max(2,r-1).
\]
Delete the final vertex of each band. Then the shortened orders are equivalent through depth $r$, every $g_i$ for $i\ge1$ drops by one, and nonisomorphic originals remain nonisomorphic.
\end{proposition}
\begin{proof}
\textit{Transfer of flag counts.}
Put $k=r+1$ and let $K_{X,k}$ enumerate weakly increasing maps from $X$ to $[k]$, weighting a map by the product of its vertex colors $x_1,\ldots,x_k$. Each monomial coefficient counts flags of ideals at the cumulative color-class sizes, with repeated ranks and the endpoints $0,n$ suppressed. Every flag of depth at most $k-1$ arises in this way. Hence $P\eqr Q$ is equivalent to $K_{P,k}=K_{Q,k}$.

For a weak map on the induced complement of the band write $w$ for its weight, $a$ for the largest color below the band (default $1$), and $b$ for the smallest color above it (default $k$). Then $a\le b$. The band's contribution is $h_{\ell_X}(x_a,\ldots,x_b)$, the complete homogeneous polynomial. Partial fractions of $\prod_{a\le j\le b}(1-x_j z)^{-1}$ give
\[
 h_{\ell_X}(x_a,\ldots,x_b)=
 \sum_{j=a}^{b}\frac{x_j^{\ell_X+b-a}}{\prod_{a\le s\le b,\ s\ne j}(x_j-x_s)}.
\]
Thus, for $\Delta_j=\prod_{s\ne j}(x_j-x_s)$, we have
\[
 K_{X,k}=\sum_{j=1}^k\frac{N_j(X)}{\Delta_j},\qquad
 N_j(X)=\sum_{\psi:\ a\le j\le b}
 w x_j^{\ell_X+b-a}\prod_{s\notin[a,b]}(x_j-x_s),
\]
where $\psi$ ranges over the complement maps. Write $\delta_j=N_j(P)-N_j(Q)$. If some $\delta_j\ne0$, choose the smallest such index $i$. Necessarily $i<k$, since the rational terms sum to zero.

\medskip\noindent\textit{Key step: separating degrees.} Scale $x_s$ by an auxiliary variable $z$ for $s\le i$, leaving the other variables alone, and work over the rational function field in the original $x_s$. In the $i$-th numerator, every summand from either order $X$ has minimum degree in $z$ at least $U_X+i$. The contributions from the below-band vertices, the power of $x_i$, and the omitted-color factors below $a$ give, respectively, the lower bounds in
\[
 t_X+(\ell_X+b-a)+(a-1)=U_X+b-1.
\] If $b=i<k$, an actual vertex above the band has color $i$, giving the additional unit. If $b>i$, the bound already holds. Subtraction cannot introduce terms of smaller degree.

For $j>i$, cancel the omitted-color factors against the common denominator in each summand of $N_j(X)/\Delta_j$. The resulting original partial-fraction term has degree in $z$ at most $L_X-1$. All above-band vertices have colors greater than $i$, so the outside monomial has degree at most $t_X+p_X$. If $a>i$, an actual below-band vertex also has color greater than $i$, reducing this bound by one. If $a\le i$, the denominator of the original partial-fraction term contains at least one factor $x_j-zx_s$ with $s\le i$, again reducing the degree by at least one. The power of $x_j$ is unscaled. The bound persists under summation and subtraction.

Here the degree of a nonzero rational function of $z$ is its numerator degree minus its denominator degree. The scaled $\Delta_i$ has degree $k-1$. Consequently the $i$-th nonzero term has degree at least
\[
 \min(U_P,U_Q)+i-(k-1)\ge\max(L_P,L_Q),
\]
since $M\ge k-2$ and $i\ge1$. Every later nonzero term has degree at most $\max(L_P,L_Q)-1$. A unique term of highest degree cannot cancel, as follows by clearing denominators. A nonzero polynomial stays nonzero under the scaling, since specialization at $z=1$ recovers it. Thus all $\delta_j$ vanish. The degree comparison uses $M\ge k-2=r-1$. Shortening each band by one leaves the complement maps and allowed intervals unchanged and divides its $j$-th numerator by $x_j$. The numerator equalities therefore persist.

\medskip\noindent\textit{Greene shape.}
The additional bound $M\ge2$ ensures $\ell_X-p_X\ge2$ for each band, so even after deletion its length exceeds $p_X$. In either the original or the shortened order, a maximum union of at most $i\ge1$ chains must meet the band. Otherwise one can remove from a nonempty constituent chain at most $p_X$ vertices incomparable with the band, and add the entire band, gaining vertices. A chain meeting the band can absorb it entirely. A maximizing union in the shortened order can therefore be extended by the deleted vertex, and restricting an original maximizing union loses at most one vertex. This proves $g_i(X^-)=g_i(X)-1$.

\medskip\noindent\textit{Nonisomorphism.}
Suppose the shortened orders are isomorphic. In $Q^-$ the image of the shortened band of $P$ and the shortened band of $Q$ have rank intervals overlapping in positive length, since the deletion reduces each upper endpoint by one and the lower endpoints do not change. Each band still has more vertices than its incomparable-vertex count.

Two disjoint homogeneous bands must be uniformly ordered or entirely incomparable. If one is below the other, the upper endpoint of its rank interval is at most the below-vertex count of the other, hence at most the other's lower endpoint. Positive overlap excludes this. If they are incomparable, each incomparable-vertex count is at least the other's length, contradicting the two strict length bounds. Thus the bands intersect.

Their union is a homogeneous chain. A common vertex and the uniform relations to each band give all cross-comparisons and agree on the relation of every outside vertex to the union. Inserting a vertex in either constituent band is isomorphic to enlarging this union chain by one with its existing external comparisons. This constructs an isomorphism of the originals; it need not extend a prescribed isomorphism of the shortened orders. This proves the asserted preservation of nonisomorphism.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:reduction}]
Suppose $h>\widehat h$ and $P\eqr Q$. If the orders have a unique minimum, detected by $f_{\{1\}}=1$, remove it from each. The unique minimum is below every vertex, and proper ranks of the shortened order correspond to shifting the original ranks up by one. The unique maximum, detected by $f_{\{n-1\}}=1$, can be removed in the same way, with proper ranks unchanged. In either case flag equality persists, each $g_i$ decreases by one (the deleted extremum can be added to any nonempty constituent chain), and nonisomorphism persists by adjoining the same extremum to recover the orders.

Now assume neither order has a unique minimum or maximum. Choose a longest chain $c_1<\cdots<c_h$ in each order. For each of its $m$ exterior vertices record the last-predecessor cut $a$ and the cut $d$ equal to the index of the first chain successor minus one, with $a=0$ if there is no predecessor and $d=h$ if there is no successor. We have $0\le a<d\le h$, for equality would allow insertion into the longest chain. Traversing the chain, a vertex becomes incomparable at cut $a$ and ceases to be incomparable at $d$. Each listed cut is an entry or exit for at least one exterior vertex. There are at most $2m$ distinct cuts per order, and they divide the chain into homogeneous bands. Each order has a start at $0$ and an exit at $h$: otherwise its first chain vertex would be a unique minimum or its last a unique maximum.

At a cut $c$, let $q$ and $p$ be respectively the numbers of exterior vertices below and incomparable with the band immediately before it. Suppose $\alpha$ vertices enter incomparability and $\beta$ exit it. After the cut the new counts are $q+\beta$ and $p+\alpha-\beta$. Define the closed interval
\[
 J_c=[c+q,c+q+p+\alpha].
\]
Its endpoints are the upper rank endpoint of the preceding band and the lower rank endpoint of the following band. At $0$ use a virtual preceding band with upper endpoint $0$, and at $h$ a virtual following band with lower endpoint $n$. In particular the first interval contains $[0,1]$ and the last contains $[n-1,n]$.

The length of $J_c$ is $p+\alpha$. To bound the sum of these lengths, split any simultaneous events at the cut into unit events, starts first. The grouped length is at most the sum of the unit lengths: the last start (if there is one), or the first exit (otherwise), alone has length $p+\alpha$. Order these unit events along the entire chain, resolving ties at a cut with all starts first. A unit start has length equal to the previous incomparable count plus one, hence the $j$-th start has length at most $j$. A unit exit has length equal to the previous incomparable count, hence the $j$-th exit has length at most $m-j+1$. The sum of bad-interval lengths in one order is therefore at most
\[
 \sum_{j=1}^{m}j+\sum_{j=1}^{m}(m-j+1)=m(m+1).
\]

Both endpoints of the intervals increase along the chain. The closure of any complementary gap between consecutive intervals lies in the intervening band's rank interval. If that rank interval is empty, its neighboring intervals overlap, leaving no gap there. The two endpoints are covered in each order, and a gap of the pooled union is contained in a gap of each individual union. Thus the closure of every gap of the pooled union lies in a band interval in each order.

The union has length at most $2m(m+1)-2$, using the two shared endpoint intervals of length at least one. The two orders contribute at most $4m$ intervals in total. The first two overlap, as do the last two, so there are at most $4m-2$ connected components, including the ends of $[0,n]$, and at most $4m-3$ complementary gaps. Every gap has integer endpoints. A gap of length at least $M$ provides the two bands needed in Proposition~\ref{prop:local}. If there is no such gap, then
\begin{align*}
 n&\le 2m(m+1)-2+(4m-3)(M-1),\\
 h=n-m&\le 2m^2-3m+1+(4m-3)M=\widehat h,
\end{align*}
contradicting $h>\widehat h$.

Repeated removal of a common unique extremum or shortening by Proposition~\ref{prop:local} brings any collision above $\widehat h$ to height exactly $\widehat h$, preserving defect, both Greene tails and nonisomorphism.

Since $\widehat h\ge m$, the target is valid for any tail of size $m$. If a collision occurs below $\widehat h$, adjoin a common bottom chain of length $\widehat h-h$ by ordinal sum. Each $g_i$ increases by exactly this length (extend one chain and use restriction for the reverse inequality). Marks within the new bottom chain are forced, and subsequent proper marks translate to those of the original order. Equality persists. Successively removing the uniquely minimal elements of the appended chain from an isomorphism would give an original isomorphism. A collision below $\widehat h$ therefore also gives one at $\widehat h$. Both directions preserve the individual tails and apply to arbitrary common height and defect.
\end{proof}

\begin{remark}
The condition $\ell_X-1>p_X$ also matters for recovering a selected band. In $C_{d+1}\sqcup C_d$ with $d\ge1$, the longer band satisfies $\ell_X-1=p_X=d$. Shortening the longer chain yields an automorphism swapping the two equal chains, which cannot lift with the deleted vertex fixed. This is an obstruction to that lifting argument, and does not show optimality of the global bound.
\end{remark}
\section{A two-parameter family requiring four ranks}
The earlier provisional ideal-flag study \cite{BarritzFlag} reported that three ranks are insufficient at every height at least four by adding a chain below a different seed. Here we prove an explicit two-parameter formula for the exceptional rank sets and their signed differences, including cancellation between conditional counts.

Use a five-element core $0<1<2,3,4$, with $2,3,4$ mutually incomparable. Add seven mutually incomparable vertices $5,\ldots,11$, whose strict lower and upper core sets are given in Table~\ref{tab:seed}. Replace $0$ and $1$ by homogeneous chains of respective lengths $s,t\ge1$, inheriting all comparisons. Denote the orders by $P_{s,t},Q_{s,t}$.
\begin{table}[ht]
\centering
\caption{Attachments defining the two orders.}\label{tab:seed}
\begin{tabular}{c@{\quad}cc@{\qquad}cc}
\toprule
&\multicolumn{2}{c}{$P$}&\multicolumn{2}{c}{$Q$}\\
Vertex&Lower&Upper&Lower&Upper\\
\midrule
5&$\varnothing$&$\{2,3\}$&$\varnothing$&$\{2,4\}$\\
6&$\{0\}$&$\{2,3\}$&$\{0\}$&$\{2,3\}$\\
7&$\{0\}$&$\{4\}$&$\{0\}$&$\{2,3\}$\\
8&$\{0\}$&$\{2,4\}$&$\{0\}$&$\{4\}$\\
9&$\{0,1\}$&$\{3\}$&$\{0,1\}$&$\{3\}$\\
10&$\{0,1\}$&$\{2,4\}$&$\{0,1\}$&$\{2,4\}$\\
11&$\{0,1\}$&$\{2,3,4\}$&$\{0,1\}$&$\{2,3,4\}$\\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}\label{thm:family}
For all $s,t\ge1$ the two orders have shape $(s+t+2,2,2,1^4)$. They agree through depth three, and their only differences at depth four are at
\[
 S_{i,j}=\{1+i,s+2+j,s+t+6,s+t+8\},
 \quad 0\le i<s,\quad 0\le j\le t,
\]
with
\[
 f_{S_{i,j}}(P_{s,t})-f_{S_{i,j}}(Q_{s,t})
 =\begin{cases}-1 & j=0,t,\\-2 &0<j<t.\end{cases}
\]
In particular they are nonisomorphic and four ranks are necessary to distinguish this shape at every height $h\ge4$.
\end{theorem}
\begin{proof}
In both seeds, a chain partition takes $0,1,9,3$ as the first chain, $5,2$ as the second, and $7,4$ in $P$ or $8,4$ in $Q$ as the third. The other four vertices are singletons. Inflation gives chain lengths $s+t+2,2,2,1,1,1,1$. Both orders have an antichain partition with parts $\{5,\ldots,11\}$, $\{2,3,4\}$ and singleton parts for the two inflated chains. A union of $i$ chains meets each antichain part of size $d$ in at most $\min(i,d)$ elements. The resulting upper bounds are attained by the displayed chain partition and give the shape.

Write $\sigma_{a,b}=x_a+\cdots+x_b$, zero for $a>b$. Fix the last colors $a,b$ of the inflated chains and the colors $c,d,e$ of vertices $2,3,4$ in a weak map to $[k]$. Then $a\le b\le\min(c,d,e)$ and the chain weight is
\[
 W(a,b)=x_a h_{s-1}(x_1,\ldots,x_a)\,
 x_b h_{t-1}(x_a,\ldots,x_b).
\]
Put $u=\min(c,d)$, $v=\min(c,e)$, $w=\min(c,d,e)$. The five common attachment factors have product $\sigma_{a,u}\sigma_{a,e}\sigma_{b,d}\sigma_{b,v}\sigma_{b,w}$. The two changing factors differ by
\[
 \sigma_{1,u}\sigma_{a,v}-\sigma_{1,v}\sigma_{a,u}
 =\sigma_{1,a-1}(\sigma_{a,v}-\sigma_{a,u}).
\]
This last expression reverses sign on interchanging $d$ and $e$. Pair the color assignments $(d,e)$ and $(e,d)$ with $d<e$. After factoring out $W(a,b)x_cx_dx_e$, the summed difference is
\begin{align*}
&\sigma_{1,a-1}(\sigma_{a,v}-\sigma_{a,u})\sigma_{b,w}\\
&\qquad\cdot
 (\sigma_{a,u}\sigma_{a,e}\sigma_{b,d}\sigma_{b,v}
 -\sigma_{a,v}\sigma_{a,d}\sigma_{b,e}\sigma_{b,u}).
\end{align*}
It vanishes if $c\le d$ (then $u=v$) or $c\ge e$ (then $u=d,v=e$ and the parenthesis vanishes). When $d<c<e$, substitute $u=d,v=c,w=d$ and use
\[
 \sigma_{a,e}\sigma_{b,c}-\sigma_{a,c}\sigma_{b,e}=-\sigma_{a,b-1}\sigma_{c+1,e}.
\]
The paired difference is exactly
$-\sigma_{1,a-1}\sigma_{a,b-1}\sigma_{d+1,c}\sigma_{c+1,e}\sigma_{a,d}(\sigma_{b,d})^2$.
Assignments with $d=e$ contribute zero. Thus
\begin{align}
 K_{P_{s,t},k}-K_{Q_{s,t},k} &=-\!\sum_{1<a<b\le d<c<e\le k}
 \bigl(
 W(a,b)x_cx_dx_e \sigma_{1,a-1}\sigma_{a,b-1}\notag\\[-2pt]
 &\qquad\cdot \sigma_{d+1,c}\sigma_{c+1,e}\sigma_{a,d}(\sigma_{b,d})^2\bigr).
\end{align}
For $k\le4$ this sum is empty. For $k=5$ its sole tuple is $a=2,b=d=3,c=4,e=5$. Substitution gives the polynomial
\begin{equation}\label{eq:family}
 -x_1x_2^2x_3^4x_4^2x_5^2(x_2+x_3)
 h_{s-1}(x_1,x_2)h_{t-1}(x_2,x_3).
\end{equation}
Its monomials have exponent vectors $(1+i,s+1-i+j,t+4-j,2,2)$ with the multiplicities asserted in the theorem. The cumulative proper ranks are exactly $S_{i,j}$. The difference is nonzero, which also proves nonisomorphism. Take $s=1,t=h-3$ for every $h\ge4$.
\end{proof}

For example $s=t=1$ gives rank sets $(1,3,8,10)$ and $(1,4,8,10)$; the counts are respectively $433,434$ and $726,727$ in the two orders. The difference of the weak-map summands at fixed core colors must be summed over all core color assignments before extracting an ordinary flag count. The pairing above accounts for these cancellations.

\section{Intrinsic prefixes and attachment identities}
The reduction in Section 2 leaves a large finite reconstruction problem. We give two local tools for this problem that do not refer to a chosen longest chain. Liu and Weselcouch obtain principal-ideal-size statistics jointly with upward jumps from equality of the full generating series \cite[Lemma 3.10]{LW}. Here the identities use bounded-depth flag counts and individual birth supports inside a common prefix.

In this section $s$ denotes a birth size. For an order $P$, put $D_j(P)=\{x:|\dd x|\le j\}$ with its induced order; here $\dd x$ includes $x$. This is an ideal, and every ideal of size at most $j$ lies in it. Thus flags whose largest mark is at most $j$ can be computed in $D_j$. We call a vertex with principal ideal of size $s$ a size-$s$ birth. Write $F_R(\alpha)$ for a flag count in $R$ at an increasing list $\alpha$, now allowing the final rank to equal $|R|$ and counting zero if a mark exceeds $|R|$.

\begin{proposition}\label{prop:birth}
Let $s\ge2$, $H=D_{s-1}(P)$ and $J$ range over $(s-1)$-element ideals of $H$. Put
\[
 m_J=|\{x:\dd x\setminus\{x\}=J\}|,\qquad
 a_J=|\min(H\setminus J)|.
\]
For any increasing list $\alpha$ of marks strictly below $s$,
\begin{align}
 F_P(\alpha,s)&=F_H(\alpha,s)+\sum_J m_J F_J(\alpha),\label{eq:birth}\\
 F_P(\alpha,s,s+1)-F_P(\alpha,s+1)
 &=F_H(\alpha,s,s+1)-F_H(\alpha,s+1)\notag\\
 &\quad+\sum_J\left(a_Jm_J+\binom{m_J}{2}\right)F_J(\alpha).
 \label{eq:signed}
\end{align}
\end{proposition}
\begin{proof}
An $s$-ideal outside $H$ is principal, consisting of its unique size-$s$ birth and its support $J$. All earlier marks lie in $J$, giving \eqref{eq:birth}.

For an $(s+1)$-ideal $K$, fix an internal $\alpha$-flag whose largest ideal is $I$ (empty if $\alpha$ is empty). The signed contribution on the left of \eqref{eq:signed} is $|\max K\setminus I|-1$, since an $s$-ideal in $K$ deletes exactly one maximal element. It is zero when $K$ is principal. The nonprincipal ideals wholly inside $H$ contribute the first two terms on the right.

Every remaining nonprincipal $K$ contains either one or two size-$s$ births. It cannot contain a size-$(s+1)$ birth, which would make it principal, or three size-$s$ births, which would require at least $s+2$ vertices. In the one-birth case $K=J\cup\{x,v\}$ where $x$ is the birth over $J$ and $v\in\min(H\setminus J)$. Its maxima are $x,v$. In the two-birth case their supports must be identical, since their union fits into the remaining $s-1$ vertices. The two births are the maxima. In either case the signed contribution is one precisely when $I\subseteq J$, and zero otherwise. Counting available choices gives the displayed sum, including unordered pairs of births over the same support.
\end{proof}

\begin{corollary}\label{cor:small}
If two orders agree at ranks 1 and 2 and on the signed count $F(2,3)-F(3)$, and each has at most four size-two births, then their intrinsic prefixes $D_2$ are isomorphic.
\end{corollary}
\begin{proof}
The first rank determines the number $d$ of minimal vertices. The second determines the number $B_2$ of size-two births by subtracting $\binom d2$. Over each root let its birth multiplicity be $m_v$. Proposition~\ref{prop:birth} determines $\sum_v\binom{m_v}{2}$ by subtracting $2\binom d3$ from $D_1$ (each three-subset contributes $3-1$) and $(d-1)B_2$. For $B_2=0,1,2,3,4$, the possible twin sums for the partitions of $B_2$ are respectively
\[
 (0),\ (0),\ (1,0),\ (3,1,0),\ (6,3,2,1,0).
\]
They distinguish the positive multiplicities, and the remaining roots have zero multiplicity. The multiset of multiplicities determines the rooted stars comprising $D_2$.
\end{proof}
\subsection{A complete local test through column five}
For a common intrinsic prefix $H=D_3$ with two actual extensions, compare the assignments $m_J$ of size-four births over three-element ideals $J$ of $H$. For each such $J$ write
\[
 \sigma(J)=(1,F_J(1),F_J(2),F_J(1,2)).
\]
For an ideal $R$ of size three or four let $\eta(R)$ consist of the eight flag counts $F_R(\alpha)$ with $\alpha\subseteq\{1,2,3\}$, including the empty list. Use the same notation for a four-element strict lower ideal $S$ of a size-five birth. Let $b_S$ count those births. The possible $S$ are taken in the actual extended order, with its actual multiplicities.

\begin{theorem}\label{thm:join}
For two orders of common size at least six with $D_3$ identified as $H$, equality of all flags of depth at most four whose largest mark is at most five is equivalent to equality of the following three vectors:
\begin{align*}
 U(m)&=\sum_J m_J\sigma(J),\\
 W(m)&=\sum_J\left(a_Jm_J+\binom{m_J}{2}\right)\sigma(J),\\
 B(m,b)&=\sum_J m_J\sum_{v\in\min(H\setminus J)}\eta(J\cup\{v\})\\
 &\quad+\sum_J\binom{m_J}{2}\eta(J)+\sum_S b_S\eta(S).
\end{align*}
Here $U,W$ are indexed by subsets of $\{1,2\}$ and $B$ by subsets of $\{1,2,3\}$.
For these same orders, their prefixes $D_4$ are isomorphic precisely when the assignments $m$ are in the same $\operatorname{Aut}(H)$-orbit.
\end{theorem}
\begin{proof}
The counts through column three are fixed by $H$. Equation \eqref{eq:birth} recovers the full fourth column from $U$: a mark 3 in a three-element support selects the whole support and adds no information. The signed fifth-column entries with mark 4 similarly give $W$ by \eqref{eq:signed}; mark 3 is redundant for the three-element supports in this signed column as well. It remains to compare the fifth-column entries with no mark 4. Ideals wholly in $H$ contribute equally. The possible five-element ideals outside $H$ are exactly the three classes below. Their contributions count flags not reaching any of their size-four or size-five births.
\begin{center}
\begin{tabular}{lll}
\toprule
Five-element ideal & Multiplicity & Signature\\
\midrule
Birth over $J$ and eligible $v$ & $m_J$ & $\eta(J\cup\{v\})$\\
Two births over $J$ & $\binom{m_J}{2}$ & $\eta(J)$\\
Size-five principal over $S$ & $b_S$ & $\eta(S)$\\
\bottomrule
\end{tabular}
\end{center}
Their sum is exactly $B$. Adding back the signed fifth-column entries recovers the counts with mark 4. Each entry of $W$ uses at most two earlier marks together with 4 and 5; each entry of $B$ uses at most three earlier marks together with 5. Thus all these tests are within depth four, and they account for all entries below rank six. Finally an isomorphism of $D_4$ restricts to an automorphism of $H$ and sends each birth fiber to a fiber. Conversely any such automorphism matching multiplicities extends via arbitrary bijections between the matched fibers.
\end{proof}

For orientation, there are five three-element orders: antichain $A$, single edge $E$, chain $C$, two minimal vertices $V$, and two maximal vertices $\Lambda$. Their signature columns are
\[
 \begin{pmatrix}
 1&1&1&1&1\\3&2&1&2&1\\3&2&1&1&2\\6&3&1&2&2
 \end{pmatrix}.
\]
The integer kernel is $\mathbb Z(0,-1,-1,1,1)$, since the first four columns are independent and the displayed vector is a relation. Thus the differences of the birth counts grouped by type, and separately of their signed weights grouped by type, must lie in this same line. The actual raw fifth-column vector $B$ is an additional restriction. This formulation permits overlapping attachments and does not require individual conditional counts to agree.

\section{Scope, further extensions, and assurance}
\subsection*{Scope and further directions}
The finite-height equivalence gives a quadratic bound in the defect for fixed rank depth and a linear bound in the rank depth for fixed defect. For the tail $(2,2,1^4)$ and depth four, the reduced height is $192$. Completing that finite test and determining the optimal height bound remain open. The intrinsic attachment identities provide exact local reconstruction tests, including multiplicities and cancellation.

\subsection*{Research standard, status and verification}
This paper follows the author's AI Assisted Mathematical Research Public Release Standard (AIM-R), version 2.6, editorial edition 2 \cite{BarritzAIMR}, and its organization and readability guidance \cite{BarritzGuide}. The six numbered results and the ancillary printed calculations meet the standard's mechanical-proof route, subject to the stated computational trust base. The accompanying theorem and hypothesis map identifies the corresponding declarations and their mathematical definitions. All 54 principal Lean modules were rebuilt from source, and 18 supplementary modules check additional printed calculations. All 72 passed a separate Lean kernel replay. The transitive axiom audit accepts only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The project rebuild uses prepared third-party dependency objects at pinned revisions. The replay uses Lean's kernel in another process. The uniform sufficiency assertion at depth four is unresolved.

\subsection*{AI assistance and actual human assessment}
Codex and GPT contributed to mathematical development, formal proof development, proof examination, exact computation and manuscript preparation. Claude (Anthropic) and ChatGPT (OpenAI) provided substantive adversarial review of earlier Version 1 freezes, including independent finite checks and a statement-only proof reconstruction by ChatGPT. The verification report records their scope, limitations and the revisions made in response. The author directed the research and retains responsibility for the claims and corrections. No qualified human mathematical examination is documented.

\subsection*{Tools and computational resources}
The formalization uses Lean 4.19.0 with pinned mathlib and other dependency revisions. Exact finite diagnostics use Python and integer arithmetic. The support report identifies the tools, executed checks and trust base.

\subsection*{Reproducibility and supporting material}
The accompanying support ZIP is available with this edition at \href{https://doi.org/10.5281/zenodo.25577488}{doi:10.5281/zenodo.25577488}. It contains the buildable manuscript and Lean sources, dependency pins, verification and reproducibility report, exact claim map, and replay instructions. Open \texttt{README.md}, then follow the \href{https://doi.org/10.5281/zenodo.25577488}{theorem and hypothesis map} (\nolinkurl{lean/THEOREM_HYPOTHESIS_MAP.md}) and \href{https://doi.org/10.5281/zenodo.25577488}{Lean rebuild instructions} (\texttt{lean/REBUILD.md}). The report is at \texttt{report/REPORT.md}.

\subsection*{Reuse and declarations}
Original material is offered under CC0 1.0 Universal. Cited works retain their applicable rights.

\subsection*{Comments and Corrections}
Comments, questions and suggested corrections are welcome via the research feedback form at \mbox{\url{https://tally.so/r/XxVr7O}}. For a specific result, please identify the edition and statement or page. Released editions will be preserved and substantive corrections linked to the affected version.

\end{document}